\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[textwidth=151mm,textheight=237mm,headheight=15pt,headsep=7mm,footskip=10mm]{geometry}
\usepackage{xcolor,fancyhdr,xurl}
\definecolor{ink}{HTML}{174E60}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{bookmarksopen=true,bookmarksopenlevel=1,pdftitle={Preimage Counts Do Not Determine Jordan Block Growth in Cellular Automata},pdfauthor={Eirik Strøm},pdfsubject={Periodic fibres and Jordan blocks of inverse scans},pdfkeywords={cellular automata, preimages, synchronization, Jordan form}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\sub}[1]{\par\medskip\noindent{\bfseries #1.}\enspace}
\input{glyphtounicode}
\hypersetup{pdflang={en-GB}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Preimage Counts Do Not Determine\\Jordan Block Growth in Cellular Automata\par}
\vspace{9pt}
{\large Eirik Str{\o}m}\par
\smallskip
{\small Project direction and methodology\enspace $\cdot$\enspace AI use detailed in Section~\ref{sec:formal}}
\end{center}
\begin{abstract}
How much of an inverse scan is determined by the number of predecessors
of each periodic word? For any finite list of positive rational numbers
$\gamma_i$, we construct left-permutive nearest-neighbour cellular
automata on a common alphabet. At every indexed width and time they
agree on each preimage count and on the members of every multiple
fibre. At each positive depth $t$ their ordered pair matrices have the
same nonzero eigenvalues with multiplicities, yet their largest Jordan
blocks at the positive spectral radius have sizes $\lceil\gamma_i t\rceil$.
We determine the entire partition at that root. Three rules on eight
letters give all partitions of three at depth three. A second construction
keeps two rules conjugate through any prescribed width and identical on
short periodic trajectories at every width. We compute the first
difference in their fixed-point counts.
\end{abstract}
\section{Three scans with the same counts}\label{intro}

Suppose we know, for every circular word, how many predecessors it has
after one step, two steps, and so on. We can then count how often two
different inputs have the same image. Can we also tell how long an
inverse scan can keep two possible pasts apart?

Consider three rules on eight letters. At depth three their matrices for
pairs of possible pasts all have characteristic polynomial
\[
                     (x-2)^3(x-1)^6
\]
after removal of the powers of $x$. Even the inputs in every multiple
fibre agree, at every width and time. Yet the three rules give the
following different answers at the positive spectral radius.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Rule parameter & Block sizes at $2$ & Largest size & Order of the nonreset probability\\
\midrule
$1$ & $(3)$     & $3$ & $r^2 4^{-r}$\\
$2$ & $(2,1)$   & $2$ & $r 4^{-r}$\\
$3$ & $(1,1,1)$ & $1$ & $4^{-r}$\\
\bottomrule
\end{tabular}
\end{center}
Here $r$ independent uniform output letters are read from right to left.
A reset means that every starting boundary gives the same final boundary.
The last column gives orders up to positive constant factors as
$r\to\infty$. We give the rules below and compute the polynomial
in Section~\ref{eight}.

The distinction is between closed walks and paths that need never
return. A closed walk records a collision on a ring. A path can leave
one strongly connected component and enter another of the same spectral
radius. We will arrange such passages by adjoining letters that occur
only in sectors where the forward map is a permutation. Each passage
costs a prescribed number of rows of the inverse computation. Repeating
it sets the rate at which the largest block grows with depth.

\subsection{The observations}
Let $A$ be a finite alphabet of at least two letters. A span-one rule
updates site $i$ by $f(x_i,x_{i+1})$, simultaneously at all sites.
Throughout, $x\mapsto f(x,r)$ is a permutation for every $r$
(\emph{left permutivity}). We write $F$ for the induced map and $F_n$
for its restriction to indexed rings of width $n\ge1$. We keep the
origin, even when a word has a shorter period. At time $t\ge0$ put
\[
 D_t(y)=|F_n^{-t}(y)|,\qquad
 N_k(n,t)=\#\{y\in A^n:D_t(y)=k\}\quad(k\ge0).
\]
The subscript $n$ on $D_t$ is implicit. We use the totals
\[
 C=\sum_k k(k-1)N_k,\qquad G=N_0,\qquad
 L=\sum_{k\ge1} k\log_2(k) N_k .
\]
Thus $C$ counts ordered collisions of distinct inputs, $G$ counts
missing outputs, and $L/|A|^n$ is the information loss in bits for a
uniform input.

At depth $t\ge1$ use the entire declared right window of $t$ letters.
Given this boundary and one output of $F^t$, solve for the input
immediately to the left, prepend it and discard the last boundary
letter. The solution is unique by composition of permutations, since
the evolution strictly to the right is independent of the site being
solved. For a declared span $w$ the same convention uses $wt$ letters.
Use ordered pairs of distinct boundaries. Apply the \emph{same} output
letter to both, deleting the transition if the successors agree. The
matrix $Q_t$ has sources in rows and one edge per surviving letter,
including parallel edges.

At a positive spectral radius $\rho_t$, write $h_t$ for the largest
Jordan block size at $+\rho_t$, called the \emph{height}. Our spectra
are complex, with algebraic multiplicity. Write $\rho=\rho_1$.
The slope, when it exists, is $\lim_{t\to\infty}h_t/t$. We say that
the two losses are \emph{jointly additive} when, for each fixed $t\ge1$,
\begin{equation}\label{errors}
 V(n,t)-tV(n,1)=o(\rho^n)\quad(n\to\infty),\qquad V=C,G .
\end{equation}
All positive widths enter this limit.

\subsection{Simultaneous realization}
\begin{thm}\label{main}
Let $\gamma_1,\ldots,\gamma_b$ be a nonempty finite list of positive
rationals, with repetitions allowed. Choose any positive common multiple
$m$ of their reduced numerators and put
\[
          j_i=m/\gamma_i,\quad d=\max(2,j_1,\ldots,j_b).
\]
There are left-permutive span-one rules on the same $(2d+2)^m$ letters
with the following properties.
\begin{enumerate}
\item At every $n\ge1$ and $t\ge0$ the counts $D_t(y)$ agree for
each specified output $y$. Every fibre of size at least two has the
same members. The equivalence relations on inputs defined by equality
of images coincide, as do all first coalescence times, allowing infinity.
\item At each depth $t\ge1$ the nonzero spectra of $Q_t$ agree and
the radius is $2^m$. Both estimates in \eqref{errors} hold.
\item For rule $i$, at every $t,k\ge1$,
\begin{equation}\label{null}
 h_t=\lceil\gamma_i t\rceil,\qquad
 \dim\ker(Q_t-2^m I)^k=\min(mt,kj_i).
\end{equation}
For $mt=aj_i+s$, $0\le s<j_i$, the blocks at $2^m$ have sizes
$a+1$ repeated $s$ times and $a$ repeated $j_i-s$ times, omitting zeros.
\end{enumerate}
\end{thm}

For a given rule of positive radius, the slope exists
\cite[Theorem~1.3]{spec}. With one critical component per layer at
every depth, the least gap between accessible critical components
determines the height \cite[Proposition~9.1]{spec}. Here we choose
the gaps in the fine rules and group sites to realize several slopes
$\gamma_i$ at once, keeping every named preimage count fixed.

The alphabet size is an upper bound. The partitions are prescribed
only at the positive root. Repeated slopes may reuse a rule.
All parameters are fixed before the width or time varies.

\sub{The rules}For a fine alphabet take the active letters $0,\ldots,d$
and markers $\mu_0,\ldots,\mu_d$. Define $H$ to fix active letters,
send $\mu_0$ to $1$ and all other markers to $0$. Write
$\pi=(1\ 2\ \cdots\ d)$ fixing $0$ and $\sigma=(0\ 1)$.
We give the input $U_y(r)$ recovered from output $y$ with right
neighbour $r$. For $j=j_i$, use
\begin{align}
 U_y(r)&=\sigma^{[H(r)\in\{1,d\}]}\pi(y)
                       && (y\text{ active}),\label{active}\\
 U_{\mu_u}(r)&=\mu_u && (j=d),\nonumber\\
 U_{\mu_u}(r)&=\mu_{\tau^{[H(r)=1]}P_j(u)} && (j<d),\label{marks}
\end{align}
where $P_j=(0\ 1\ \cdots\ j+1)$ fixes the remaining indices,
$\tau=(1\ 2)$, and brackets denote indicators. At fixed $r$ these
are permutations in $y$. Take $m$ fine steps per update and group
$m$ consecutive sites in spatial order starting at the origin.
The opening example uses $m=1$, $d=3$.

The identities above also distinguish the names of outputs from the
names of their predecessors. On a one-site fine ring the predecessor of
$\mu_0$ is $\mu_0$ for $j=d$ and $\mu_1$ for $j=1$. Agreement of
singleton occupants would fix the entire map here.

\sub{Further questions}How much can finite observations of the
dynamics add? Theorem~\ref{clock} gives two rules conjugate by
rotation-equivariant involutions through any prescribed width and
agreeing on all short returning trajectories at every width. We compute
the first discrepancy in their fixed-point counts. Sections~\ref{bases}
and~\ref{control} give other alphabet costs and a sharp delay bound for
the finite control behind \eqref{marks}. Section~\ref{tagged} treats a
different obstruction. Even the numbers and periods of critical
components in every layer can agree while the heights differ by an
arbitrarily large factor or by a fixed additive constant.

\section{What a closed scan determines}\label{scans}

\subsection{Words and repetitions}
Scanning a nonempty output word $y$ from last to first acts on single
boundaries by $T_y$. Let $c_l(T_y)$ count its $l$-cycles. For cyclic
preimage traces see McIntosh~\cite[(26)]{mc}, Jeras and
Dobnikar~\cite[\S\S4.4--4.5]{jd} and Powley and Stepney~\cite[(24)]{ps}.
Nobe and Yura~\cite[(4), Theorem~1]{ny} encode the output words in a
single noncommutative trace. For a primitive block we use the cycle
count of Mariot et al.~\cite[Lemma~6 and end of \S3]{mariot}, aligning
the origin and reading the closure graph backwards.

\begin{lem}\label{words}
At fixed positive depth, $D_t(y)=|\operatorname{Fix} T_y|$ and
\[
                   D_t(y^s)=\sum_{l\mid s} l c_l(T_y)\qquad(s\ge1).
\]
Equality of named counts at every width implies equality of these cycle
profiles and of all nonzero spectra of the ordered distinct-tuple
matrices, for every positive tuple size and every common choice of
complex scalar label weights.
\end{lem}
\begin{proof}
An input on the ring fixes the starting boundary at the chosen cut.
Conversely repeat a closed scan periodically. After one window length
of insertions every slot has been overwritten. Each boundary is therefore
the actual window in the reconstructed periodic input, even for widths
shorter than that window. This gives the bijection. Repetition raises
$T_y$ to a power, and subtraction over proper divisors recovers the
cycle counts.

For ordered $a$-tuples of distinct states let $Q_{a,u}$ be the matrix
for letter $u$, deleting every merger. A tuple fixed after the whole
word could never have merged. Its entries can be chosen in
$(D_t(y))_a$ ways, a falling factorial. Thus for $R=\sum_u z_u Q_{a,u}$
and scalar weights $z_u$,
\[
 \operatorname{tr}R^n=\sum_{y\in A^n}(D_t(y))_a\prod_{i=0}^{n-1}z_{y_i},
 \qquad
 -\log\det(I-vR)=\sum_{n\ge1}\operatorname{tr}(R^n)\frac{v^n}{n}.
\]
Expand in scan order. For the second identity take the formal logarithm in
Berstel and Reutenauer~\cite[Prop.~2]{br} with $u\mapsto vz_u$.
The empty matrix has determinant one.
\end{proof}

In particular $\operatorname{tr}Q_t^n=C(n,t)$. McIntosh's tensor
powers~\cite[Higher moments]{moments} give ordinary moments, allowing
repetitions. A fibre of size three contributes nine ordered pairs
with repetition and six pairs of distinct inputs. The latter convention gives
the factorial moments used at ranks two through four for elementary
rules in~\cite[\S4, Theorem~2]{scanned}. For pair diagrams and
off-diagonal cycles see McIntosh~\cite[\S11]{mc} and
Sutner~\cite[proof of Theorem~2.1]{sutner}.

Traces see a block of size
$k$ at $\lambda$ exactly as $k$ singleton blocks at $\lambda$.
To distinguish them we need access between components.

\subsection{Stacks and intervals}\label{stack}
We recall the precise results of~\cite{spec} used below. For a span-one
rule let $T_y(r)$ now denote the one-step inverse letter. In the
\emph{cascade} at depth $t$ a boundary is a stack $r_1,\ldots,r_t$.
A scan sets
\[
       z_0=y,\qquad z_i=T_{z_{i-1}}(r_i)\quad(1\le i\le t)
\]
and stores $(z_1,\ldots,z_t)$. Use the same pair and merger conventions
as for $Q_t$ and denote the resulting matrix by $K_t$. A component
means a strongly connected component, critical when its internal radius
is the positive radius of the full matrix. Its period is the gcd of
its closed walk lengths. Access allows arbitrary intervening vertices.

For each rule the radius stays $\rho$ at every positive depth.
The window and stack matrices have identical nonzero Jordan structure.
Their cyclic components correspond with access, periods and internal
nonzero spectra preserved~\cite[Propositions~2.3 and~7.1]{spec}.
On stacks the first differing row $i$, counted from the top starting at
one, never decreases along a surviving path. On cycles this corresponds
to merger layer $t-i+1$ in the window presentation. The comparison
concerns cyclic components. Transient boundaries need no bijection.

By Rothblum's index theorem~\cite[Theorem~3.1(2)]{roth}
(see also~\cite[\S4]{sch}), the height is the largest number of distinct
critical components on a path. For independent uniform labels on $B$
letters, the probability of no reset after $r$ letters has order
\begin{equation}\label{tail}
             \Theta_t\!\left(r^{h_t-1}(\rho/B)^r\right)
             \qquad(r\to\infty).
\end{equation}
Indeed the sum of entries of $Q_t^r$ counts each nonreset word at least
once and at most the number of ordered pairs. See~\cite[Proposition~7.4]{spec}
for the interval and nonreset estimates. The fact that no peripheral block is
larger than the largest one at the positive root is also stated
in~\cite[\S7]{afp}. The pair construction also occurs in
Berlinkov~\cite[\S2]{ber}, following the synchronization rate analysis
of Travers and Crutchfield~\cite{tc}. Uniform letters give identical
future label laws at every state, so we use the counting argument
directly, without a probabilistic distinctness assumption.

\sub{Two tests from the earlier theory}
When $Q_1$ has one critical component $D$, let $Y$ and $U$ be its
bi-infinite output and first inserted-input shifts, respectively, in
spatial order. A sufficient test for \eqref{errors} at all fixed depths is
\begin{equation}\label{shift}
                         F^a(Y)\ne U\qquad(a\ge0).
\end{equation}
Indeed, at horizon $T$ the test in~\cite[Proposition~3.4]{spec}
requires only $0\le a\le T-2$. Conversely, the $C$ estimate alone at every fixed
depth gives one critical component per row, of the period of $D$
\cite[Propositions~2.4 and~8.1]{spec}. Indeed the layer traces
$C(n,l)-C(n,l-1)$ then differ from $C(n,1)$ by $o(\rho^n)$.
Divide by $\rho^n$ and average against each conjugate peripheral phase
over all widths. This recovers equal peripheral multiplicities.
Each critical component contributes one simple positive root internally,
and its period counts its peripheral roots.

\begin{lem}[Placement of links]\label{gap}
Suppose every depth has one critical component in each row. Minimize
the positive displacement between accessible critical components over
all depths, calling the result $g$ and using $\infty$ for the empty
minimum. In every interval of $r\ge1$ consecutive rows, the maximum
number of critical visits, and the height of its principal submatrix,
are
\[
           \mathcal H(r,g)=\lceil r/g\rceil\quad(g<\infty),\qquad
           \mathcal H(r,\infty)=1.
\]
\end{lem}
\begin{proof}
We recall the interval and gap arguments of~\cite[Propositions
7.4 and~9.1]{spec}, using the lifts of Lemma~7.2 and
Proposition~7.3 there. The position of each link will matter.
No path between vertices of an interval can leave it. Truncate to the
interval. Every shorter pair extends by a common prefix and arbitrary
tails. At each source the common prefix permutes the entering label,
so each outgoing edge below lifts uniquely, with labels possibly
permuted. Above a critical component the critical lifts are precisely
the terminal components for edges over its \emph{internal} edges.
Indeed the pulled-back positive Perron vector gives the eigenvector
equation on a terminal lift and a strict inequality somewhere on a
nonterminal one. A terminal lift covers the base component by lifting
paths. The interval already contains critical components of full radius.

Consequently a connection projects to depth equal to its displacement
plus one. Conversely it lifts into any fitting interval from each
critical source lift to some critical target lift. Follow the connection
from a suitable projection, then continue over internal target edges to
a terminal component. Uniqueness in the shared row lets us concatenate
translated links. With finite $g$ we can thus visit
$1+\lfloor(r-1)/g\rfloor$ components and no more. With no link one
visit is possible. Apply the index theorem on the interval.
\end{proof}

\section{Letters that delay a disagreement}\label{marker}
We first separate the two jobs performed by a marker. It gives a
starting point for inversion on a ring and can carry a disagreement
down a stack. The first property is common to all the rules below.

Let the active rule $B$ on $a$ letters have positive radius $\rho$,
one critical component $D$ at depth one and joint additivity. Choose
an ordered pair $(p,q)\in D$ and write $\delta$ for the least gap of
Lemma~\ref{gap} for $B$. The case $\delta=\infty$ is conditional
throughout. Extend the alphabet by a disjoint set of markers. Let $H$
fix active letters. For active $y$ recover $T_y(H(r))$ using the base
inverse. For marker $y$ use either of the following prescriptions.

\sub{Cyclic markers}Use $M\ge3$ markers indexed from $0$ to $M-1$.
Map index zero to $q$ and the others to $p$ under $H$. The closed
version returns the marker unchanged. For delay $1\le g\le M-2$ apply
the cycle $P_g$ of \eqref{marks}, then exchange indices $1,2$ if
$H(r)=q$.

\sub{Binary markers}Use all bit strings of length $l_0\ge2$. Read
the first bit as $p$ or $q$ for $0$ or $1$. In the closed version
toggle the last bit by $[H(r)=q]$. For $2\le l\le l_0$ rotate
positions $1,\ldots,l$ one place left, then toggle the new bit at $l$
by the same indicator. Here $g=l-1$.

\begin{thm}[Marker extensions]\label{extensions}
For total alphabet size $b$, both prescriptions give left-permutive
rules with
\begin{equation}\label{hist}
 N_k(n,t)=N_k^B(n,t)+[k=1](b^n-a^n)
 \qquad(n\ge1,\ t,k\ge0).
\end{equation}
They preserve $C,G,L$, joint additivity and the nonzero pair spectrum
at every positive depth. Each row has one critical component of the
period of $D$. The closed height is $\mathcal H(t,\delta)$ and the delayed
height is $\mathcal H(t,\min(\delta,g))$, with $\mathcal H$ as in Lemma~\ref{gap}.
The tail \eqref{tail} holds with alphabet size $b$. At each fixed
width the histogram eventually stabilizes.
\end{thm}
\begin{proof}
At a fixed neighbour the table permutes outputs separately within
each type. The forward rule therefore preserves the type at each site.
A marker output determines the $H$-value of its input regardless of
the neighbour. For the cycle, the final exchange leaves $H$ unchanged.
For the strings the first bit is either unchanged or the old second bit.
Start with this value at a marker site and solve to the left for $n$
successive inputs, ending at that same site. The last inversion
reproduces the starting value. This works even for $n=1$ and gives
exactly one predecessor. Each sector containing a marker is permuted,
while the all-active sector follows $B$. This proves \eqref{hist}
for all powers. Traces give the spectral claim. At fixed width the
decreasing images stabilize and the map then permutes that image,
reordering the fibre sizes. Stabilization of the histogram alone
does not imply convergence of the count for a fixed output.

\sub{The cost of leaving the active alphabet}
In a stack pair let $e$ be the first row where the two old $H$-values
differ, or infinity if there is none. At infinity the next scan merges.
An active scan fills the stacks with active letters and cannot decrease
$e$. A closed marker scan makes $e$ infinite.

For a delayed cyclic marker, at the first actual new difference, say
row $f\ge e$, the two new indices must be $1,2$ in some order.
After $s$ further rows, $0\le s<g$, both are in $[1,2+s]$.
Indeed no advance in this range can yet wrap, and exchanging $1,2$
respects the bound. Thus the first new effective difference is at least
$f+g$, if present. For binary markers the difference of the two
indicators is injected by exclusive-or at position $l$. The difference
strings start at zero. Each injection needs $l-1$ further rows to
reach the first bit. In either case the new $e$ is at least $e+g$.
Consequently no cycle uses a marker. All cyclic components retain
their internal edges, and only active stacks occur in them. Their
periods and the uniqueness in each row follow from Section~\ref{stack}.
Between critical endpoints an active path costs at least $\delta$
if it changes row, and any path using markers costs at least $g$.

\sub{Reaching a critical target}
Every base link persists. To realize the new gap use depth $g+1$.
Choose a top critical pair projecting to $(p,q)$ by the restricted
lift in Lemma~\ref{gap}. Feed marker zero or the all-zero string.
For the cycle the first indices are $1,2$. The second then advances
to $2+s$ for $s<g$ and wraps to zero at $s=g$. The first stays
positive and at most $1+s$ through $s=g$, independently of the tail
controls. For strings the first injected bits reach the front exactly
at row $l$. In both cases the new effective stacks agree above the
bottom, with bottom pair $(p,q)$.

The common effective prefix permutes the incoming active label. Choose
it to give an internal edge from $(p,q)$ at the bottom. The stacks are
now active and distinct only at the bottom. Continue above internal
edges of $D$ to a terminal component there. This gives a critical
destination even if the first arrival was transient. Lemma~\ref{gap}
and \eqref{tail} finish the proof.
\end{proof}

\section{The active alphabet and its exact gap}\label{small}
The role of the two controls $1,d$ in \eqref{active} is most visible
before adding markers. The control at $d$ keeps a moving symbol in
the output shift test. It also determines where the first longer
connection can end.

\begin{prop}\label{activegap}
The active restriction of \eqref{active} has joint additivity, radius
two, one primitive critical component per row and least gap $d$.
The fine rule \eqref{active}--\eqref{marks} has the same properties
with least gap $j$. Every interval of $r$ rows then has height
$\lceil r/j\rceil$.
\end{prop}
\begin{proof}
Write $x/y$ for an ordered pair of stacks, top first. A one-step
difference survives only under opposite control values and labels
$0,d$. It then lies in $D=\{0/1,1/0\}$. On $D$, $0$ preserves the
orientation and $d$ reverses it. Thus the only cyclic component has
the two-by-two all-ones matrix. Its output shift is full on $\{0,d\}$
and its first-input shift full on $\{0,1\}$, since successive
orientations determine the required labels. Put a single $d$ in a
background of zeros. After $a$ steps the site $a$ places to its left
has value $d$ and all sites farther left are zero. This follows from
$B(0,d)=d$ and $B(0,0)=0$. Thus \eqref{shift} holds. The radius and
row conclusions follow by Section~\ref{stack}.

\sub{Exclusion at depth $d$}
Let $X=0^{d-1}1$ and $Y=1\,2\cdots d$. From $X/Y$ the label $0$
reproduces the pair and $d$ reverses it. After the first row both
controls are off through row $d-1$ and both are on at the last row.
Every other label merges the tracks, as the controls agree after row
one. The pair and its reversal are therefore the top critical component
and have no surviving exit. A gap smaller than $d$ could be placed
starting at the top of this very stack by Lemma~\ref{gap}, a
contradiction.

\sub{Access at depth $d+1$}
Use juxtaposition for appending letters. Set
$\epsilon=[d=2]$, $U_b=X2/Yb$ for $b=0,1$, and let $R$ reverse
tracks. Directly from \eqref{active},
\[
 U_b\xrightarrow{0}U_{1-b},\qquad
 U_b\xrightarrow{d}R U_{1-\epsilon}.
\]
The old tail $2$ activates the control exactly when $d=2$.
The four vertices including reversals communicate, since zero changes
$b$ and $d$ changes orientation.

For the bottom component put $W_a=a\,(a+1)\cdots d\,0^{a-1}$ for
$1\le a\le d$, $W_{d+1}=0^d$ and $V_{a,b}=W_a b/W_a(1-b)$.
Label $a$ takes $V_{a,b}$ to $V_{a+1,b}$ for $a\le d$.
The positive run advances, the old $d$ switches the wrap to zero,
and zero reaches the bottom. At $a=d+1$ use $0$ for a loop.
A second choice, $0$ for $a=1,d$ and $d$ otherwise, returns to
$V_{1,1-b}$. Indeed the first inserted letter is $1$, the rest
advance through $d$, and the bottom orientation flips. These choices
give strong connectivity also for $d=2$.

Both sets carry two internal edges per vertex, hence have radius two.
They are entire critical components. A proper irreducible enlargement
would increase the radius by strict Perron comparison. Finally
\[
                   U_{1-\epsilon}\xrightarrow{1} V_{2,\epsilon}.
\]
The common prefix starts at $2$, runs to $d$ and ends in zero.
The last controls are $\epsilon,1-\epsilon$. At $d=2$ this reads
$012/120\to201/200$. This proves the exact active gap.
Apply Theorem~\ref{extensions} with $(p,q)=(0,1)$ and $M=d+1$,
using the closed rule for $j=d$. Lemma~\ref{gap} gives every
translated height.
\end{proof}

\section{From intervals to Jordan blocks}\label{blocks}

\subsection{The fine partition}
A largest block of size two at multiplicity four is compatible with
both $(2,2)$ and $(2,1,1)$. We need to determine how much of the
generalized eigenspace survives each successive power of the shift.

\begin{prop}\label{weyr}
At fine depth $N\ge1$ and parameter $j$ the nullities of
$(Q_N-2I)^k$ are $\min(N,kj)$ for $k\ge1$.
\end{prop}

This matrix implication also follows from Richman and
Schneider~\cite[Theorem~5.6]{rich}. To see exactly how their Weyr
criterion applies, take the singular $M$-matrix $2I-K_N$.
Its singular classes are precisely the critical components. Order
them by access, sources above targets, including access through
subcritical classes. Starting with maximal elements, row $i$ is
in level $1+\lfloor(i-1)/j\rfloor$ by the lower gap bound and the
links of displacement $j$ at every position. For a nonempty subset
in the next level with largest row $b$, the largest row in its
predecessor set in the preceding level is $b-j$. This predecessor
exists and every other one has index at most $b-j$. Hence disjoint
nonempty subsets cannot have identical predecessor sets. The criterion
gives the level sizes as Weyr increments. The construction supplies
the required access order. We give the flag argument as well to make
the transfer to the grouped rule explicit.

\begin{proof}
Let $K_N$ act on columns. The space $V_i$ supported on the first $i$
row groups is invariant because first differences never move upwards.
On the generalized $2$-space $W$ put $W_i=W\cap V_i$, $W_0=0$.
Each diagonal group contributes one simple occurrence of $2$, so
$\dim W_i=i$. For $a<b$ the natural injection
$W_b/W_a\to V_b/V_a$ fills the generalized $2$-space by dimension.
The quotient on the right is the interval of rows $a+1,\ldots,b$.

Write $D=(K_N-2I)|_W$. The last $\min(i,j)$ rows through $i$ have
height one. Thus $D W_i\subseteq W_{\max(0,i-j)}$. When $i>j$,
rows $i-j$ through $i$ have height two, so $D$ acts nontrivially on
$W_i/W_{i-j-1}$. Since $DW_{i-1}\subseteq W_{i-j-1}$, an adapted
basis satisfies
\[
       Dw_i=c_i w_{i-j}\pmod {W_{i-j-1}},\qquad c_i\ne0 .
\]
For $i>kj$ the leading coefficient of $D^kw_i$ at $i-kj$ is a
product of $k$ nonzero coefficients. Earlier vectors with $i\le kj$
are killed. Distinct leading positions give rank $\max(0,N-kj)$.
The shift is invertible off $W$, and the window comparison of
Section~\ref{stack} preserves the nonzero primary structure.
\end{proof}

\subsection{Changing the units of time and space}\label{grouping}
We use the grouping operation of Mazoyer and Rapaport as described by
Durand-Lose~\cite[Definition~7]{durand} and the rescaling notation
of Delorme et al.~\cite[p.~3]{bulking}. We spell out its effect on
inverse windows.

\begin{lem}\label{power}
For a fine span-one rule $F$, use $E=F^m$ with declared span $m$,
then group $m$ consecutive sites to give $\widehat F$. At depth $t$
and $N=mt$, the pair matrices of $E$ and $\widehat F$ are respectively
$Q_N(F)$ and, up to relabelling, $Q_N(F)^m$. Grouped counts at width
$n$ use fine width $mn$ and time $mt$.
\end{lem}
\begin{proof}
The first window is literally that of the fine iterate. One output
block needs only its own and the next input block. Given the latter,
solve the former from right to left, proving left permutivity.
Flatten the $t$ right blocks to $N$ letters and invert an output
block last letter first. After $m$ insertions the new boundary starts
with the recovered block and retains the first $t-1$ old blocks.
A merger persists, and reversing the list of path labels gives the
unique block label. This proves the matrix power with multiplicities.
Concatenation from the origin intertwines the ring maps, including at
width one by periodic extension.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
The positive integers $j_i$ are available by divisibility. Use the
same fine alphabet and the same grouping for all of them. The proof
of Theorem~\ref{extensions} gives the identical active fibres and
singleton complements, including time zero. Equality of image
partitions follows, and taking the first time of agreement for each
input pair proves the coalescence assertion. These statements pass
through the common concatenation. By Lemma~\ref{power} the nonzero
roots are raised to the $m$th power, adding multiplicities at
coincidences. The new radius $2^m$ also rules out a unary permutation.
For each $V=C,G$ separately put $e_s(w)=V_F(w,s)-sV_F(w,1)$.
Apply the time-change identity in the proof
of~\cite[Corollary~8.6]{spec} at width $mn$. The grouped error is
\[
             e_{mt}(mn)-t e_m(mn)=o(2^{mn}) .
\]
Here $m,t$ are fixed. The baseline is one grouped step.

All critical components of the fine cascade are primitive. Thus $2$
is the only fine root mapping to $2^m$. On its primary space
$(x^m-2^m)/(x-2)$ evaluated at the matrix is invertible, since at $2$
its value is $m2^{m-1}$. This factor commutes with the shift and leaves
its power nullities unchanged. Proposition~\ref{weyr} now gives
\eqref{null}, the height being the first $k$ with $kj_i\ge mt$.

Starting from nullity zero at $k=0$, the $k$th successive difference
counts the blocks of length at least $k$, as a block of length $l$
contributes $\min(k,l)$. For $mt=aj_i+s$ these differences are $j_i$
through $k=a$, then $s$, then zero. Subtracting adjacent differences
gives the stated partition, including $a=0$ and $s=0$.
\end{proof}

\subsection{The eight-letter calculation}\label{eight}
Set $d=N=3$. Count based closed walks of length $n\ge1$ on the
cascade. They are active and have a constant first differing row.
There the labels are $0,3$ with an even number of flips, giving
$2^{n-1}$ words and two initial orientations. The rows above are
forced. The incoming labels at this row are the new letters of the
previous row, whose old letters are the cyclically preceding ones.
Applying the forward rule determines that row's incoming labels, all
the way to the top.

If a flip occurs, both tracks attain $1$. An incoming $1$ forces
$2$ below, fixing a cyclic recurrence uniquely, and an incoming $2$
forces $3$ one row farther down. For each of the two constant
orientations the $1$ track is still forced. On the $0$ track the map
$r\mapsto[r\in\{1,3\}]$ has just the two fixed points $0,1$ as
periodic states. With a second row below, choosing $0$ permits both
continuations, while $1$ forces $2$. Thus with zero, one or two
lower rows there are respectively $1,2,3$ completions per constant
orientation. Summing gives
\[
          \operatorname{tr} K_3^n=3\cdot 2^n+2(0+1+2).
\]
Lemma~\ref{words} and the stack comparison give the opening factor.
The three partitions follow from Proposition~\ref{weyr} by the
preceding difference argument, equivalently by the cited Weyr
criterion on this access order.

\section{How long can periodic observations agree?}\label{clocks}

Use fresh parameters. Fix positive bounds $W,T$, choose
$K\ge\max(2,W-1)$ and a power of two $d\ge2$ with $2d>T$.
Our alphabet has $3(K+1)+3d$ letters. Each tag $Q_i$, $0\le i\le K$,
carries a value $0,1,2$. Tag $M$ carries a visible digit $3,4,5$ and a
residue modulo $d$. Tags stay fixed. The fast rule $F$ selects $i=0$,
the slow rule $S$ selects $i=1$. A row lists the forward images in
increasing order of the old local digit. The edge from site $Q_i$ to
its right neighbour $Q_j$ is \emph{wired} if $i=j=0$ or $i=j+1$
with $j\ge1$. Use the table synchronously.
\begin{center}
\begin{tabular}{@{}lllc c@{}}
\toprule
Site & Right & Condition & If true & Otherwise\\
\midrule
$Q_i$ & $Q_j$ & Wired and right value $2$ & $210$ & $021$\\
$Q_i$ & $M$   & Selected $i$ and right digit $5$ & $021$ & $012$\\
$M$ & Any & Right tag of type $Q$ with value $2$ & $453$ & $543$\\
\bottomrule
\end{tabular}
\end{center}
Increment the residue by one exactly when the \emph{old local} digit
is $5$. In this section a tag $Q_i$ is distinguished from the matrix
$Q_t(F)$ or $Q_t(S)$ by its argument.

\begin{thm}\label{clock}
The two rules are span-one and left-permutive. At every width
$n\ge1$ and time $t\ge0$ their named predecessor counts and input
collision partitions agree. At every positive depth their nonzero
spectra agree, with radius two. Both satisfy \eqref{errors}, and
\[
                   h_t(F)=t,\qquad h_t(S)=\lceil t/2\rceil .
\]
In the fast depth-two cascade $K_2(F)$, the shortest path from a
top-row critical component to a bottom-row critical component has
two edges.

For $n\le K+1$ a rotation-equivariant involution conjugates $F_n$ to
$S_n$. At every width and $1\le r<2d$ the fixed sets of their $r$th
powers coincide and so do the trajectories from those points.
Writing $\Delta(n,r)=|\operatorname{Fix} F_n^r|-|\operatorname{Fix} S_n^r|$,
we have $\Delta=0$ if $n\le K+1$ or $r<2d$. At the first remaining pair
$n=K+2$, $r=2d$,
\begin{equation}\label{corner}
                 \frac{\Delta(n,2d)}{2dn}=-4(-2)^{K-2}.
\end{equation}
The difference in numbers of temporal cycles of least period $2d$
at this width is $\Delta(n,2d)/(2d)$.
\end{thm}

Epperlein's conjugacy on tori~\cite[\S2]{ep} asks for a conjugating
bijection at each size, without requiring it to commute with rotation.
Here we impose the rotation condition on the short rings. The
discrepancy at the next width rules out even an unrestricted bijection
there. The pair depends on the observation bounds.

\subsection{The ternary core}\label{core}
On the all-$Q_0$ sector both rules have the ternary table
$021,021,210$ indexed by the right value. These rows are self-inverse.
The only cyclic one-step component consists of $0/2,1/2$ and their
reversals. From either displayed vertex the labels $0,1$ lead to
$0/2,2/1$, and $2$ merges. The component has radius two and period
one. Its output shift is full on $\{0,1\}$. In the first-input shift
$02,10,11$ are forbidden since they would output $2$. On periodic
words, up to rotation, the table gives
\[
 \begin{aligned}
 011&\to022\to012\to011,\\
 001&\to002\to021\to122\to011\to022\to012\to011.
 \end{aligned}
\]
At times $0,1$ modulo three the first orbit exhibits a forbidden
pair. At time two the second has $021$, and at times $5,8,\ldots$
it has $022$. This proves \eqref{shift}, hence both estimates and
the one-component assertion at every row.

Here are the critical endpoints we will use. Include the reversal of
each source, reversing its successors as well. Each group is closed
under its indicated internal choices, with two such choices per
vertex.
\begin{center}
\begin{tabular}{@{}llccc@{}}
\toprule
Depth and row & Pair & $0$ & $1$ & $2$\\
\midrule
2, top & $02/21$ & $02/21$ & $20/12$ & $11/00$\\
& $12/20$ & $02/21$ & $20/12$ & $11/00$\\
2, bottom & $00/02$ & $00/02$ & $21/20$ & $12/11$\\
& $11/12$ & $00/02$ & $21/20$ & $12/11$\\
\midrule
3, top & $021/211$ & $021/212$ & $200/121$ & $112/000$\\
& $021/212$ & $021/211$ & $200/120$ & $112/002$\\
& $120/200$ & $021/212$ & $200/121$ & $112/000$\\
& $121/200$ & $021/212$ & $200/121$ & $112/000$\\
3, bottom & $000/002$ & $000/002$ & $212/211$ & $121/120$\\
& $211/212$ & $212/211$ & $121/120$ & $000/002$\\
\bottomrule
\end{tabular}
\end{center}
The entries come from passing each recovered digit to the next row.
In the third group the first two sources reach each other and reach
the reversals of the last two. Those reach the reversed second source.
In the other groups one reaches both representatives and changes
orientation directly or via the other representative. Thus each
group with reversals is strongly connected and, by strict Perron
comparison, a whole critical component. At depth two the only exits
from the top lead to $11/00$ or its reverse and then merge under
every core scan. At depth three there is a link
\[
                200/120\xrightarrow{2}000/112\xrightarrow{0}000/002.
\]
By placement the core gap is two.

\subsection{An excursion of two edges}\label{excursion}
All $Q$ rows are permutations. At $M$ the inverse rows are $534,543$.
After recovering the old visible digit, subtract its indicator of $5$
from the residue. In a collision, any agreed input letter forces
agreement around the ring by inversion to the left. At an $M$,
output $3$ forces the same old $5$ and residue. The only possible
disagreement there is $3$ versus $4$ with the same residue. Both
force identical inversion at the next site to the left. This argument
includes a one-site ring. Without $M$, disagreement everywhere would
require every edge wired. The positive indices must then descend
strictly to the right while staying positive, leaving only the
all-$Q_0$ cycle. Thus every other tag sector is permuted.

This proves the claims on fibres and partitions for all powers. For
each map $A=F,S$, the collision total equals that of the core, so
Lemma~\ref{words} gives the spectrum and the collision estimate.
Separately every noncore output is attained, giving
$G_A(n,t)=G_{\rm core}(n,t)$ and the same identity at time one.
Subtracting $t$ times the latter proves the missing-output estimate.

All core walks persist. By the stack comparison the full cascade
has the same positive power traces as the core. Any additional closed
walk would increase one of them. Thus the cyclic components and
their internal edges are precisely the core ones. A scan fills both
stacks with its output tag. In $S$, re-entry into $Q_0$ from a
positive $Q$ tag uses $021$ regardless of value, and from $M$ uses
$012$ regardless of digit. The tracks therefore merge on re-entry.
The slow gap stays two.

In $K_2(F)$ scan $M(4,0)$ and then the core label $1$. The bar
separates the two tracks, with each stack written from top to bottom.
\[
 02/21\ \longrightarrow\
 \frac{(M(4,0),M(3,0))}{(M(3,0),M(5,-1))}
 \ \longrightarrow\ 11/12 .
\]
Only the last $5$ switches the second bottom digit on re-entry. Both endpoints are critical by the
table. A single core scan cannot connect them or their components,
and every noncore scan ends outside the critical graph. This proves
a minimum of two cascade edges for a displacement of one row. Lemma~\ref{gap} gives both
heights.

\subsection{Two independent limits on detection}\label{runs}
For a run of $l$ consecutive $Q$ sites immediately before an $M$,
record its exact set $e$ of wired internal edges. Let $N_i(e)$ count
tag words with this mask ending in index $i$. First require only a
subset $J$ of edges to be wired. If its terminal connected run has
$j$ edges, ending in zero forces $j+1$ zeros, while ending in one
forces $j+1,j,\ldots,1$, possible just when $j<K$. Earlier pieces
have the same choices. For $l\le K$ the required counts agree.
At $l=K+1$ their difference is one for the full required set and
zero otherwise. Inclusion-exclusion gives
\begin{equation}\label{mask}
 N_0(e)-N_1(e)=
 \begin{cases}
 0 & l\le K,\\
 (-1)^{K-|e|} & l=K+1 .
 \end{cases}
\end{equation}
On runs of length at most $K$ pair the words ending in zero with
those ending in one in lexicographic order within each mask.
Exchange partners and leave other endings fixed. Keep all data and
registers unchanged. Apply this involution at each $M$ cut. The runs
are disjoint and determined by the cyclic layout, even across the
origin. The map commutes with rotation. Masks stay fixed and fast
selection becomes slow selection. Tags are fixed by the dynamics, so
the involution conjugates the maps. Empty runs need no change, and
without $M$ the maps coincide. This covers $n\le K+1$.

On a trajectory returning after $r$ ticks, each $M$ has visited $5$
a multiple of $d$ times. Both rows send $5$ to $3$, so even across
the time seam there are at most $\lfloor r/2\rfloor$ visits. For
$r<2d$ there are none. The only difference between the two tables
requires just such a visit. Hence each returning trajectory of either
map is identical for the other. General short trajectories can differ
immediately.

\subsection{The first discrepancy}\label{count}
At $n=K+2$ the run involution covers every layout except one $M$
and $K+1$ successive $Q$ sites. This layout has $n$ placements.
For each mask let $Z_e^+$ and $Z_e^-$ count returning data and
registers with the terminal action selected and unselected. Endings
other than zero and one cancel, so by \eqref{mask} each placement
contributes
\[
                     \sum_e(-1)^{K-|e|}(Z_e^+-Z_e^-).
\]
At $r=2d$, zero-visit trajectories cancel. All remaining ones alternate
$5,3$ at $M$. Each phase admits $d$ starting residues, and a time
shift identifies the two phase counts. Fix $5$ at even ticks.
The first $Q$ to the right of $M$ must avoid $2$ at odd ticks so that
$3$ returns to $5$. There is no even-tick restriction.

The terminal $Q$ is constant or exchanges $1,2$ at even ticks only,
so its column is four-periodic. Given a four-periodic right column,
the next site to the left undergoes four transpositions in four
ticks. Their product is even on three letters, of order one or three.
It repeats $d/2$ times. Since $d/2$ is a power of two, a returning
value already returns after four ticks. Induct to the left. Conversely
any such four-tick solution repeats through $2d$ ticks with the register
closing at the end. The register itself need not close after four.

Write $[c]$ for a basis vector indexed by a four-bit column recording
occurrences of $2$ at ticks $0,1,2,3$. On a wired edge let $B[c]$
sum the columns emitted by all returning starting values of the site
to its left. For an unwired edge $B_0[c]=B[0000]$. Each bit $0$
uses $(1\ 2)$ and each bit $1$ uses $(0\ 2)$. Iterating these four
permutations from $0,1,2$ gives
\[
\begin{array}{ll}
 c & B[c]\\ \hline
 0000,1111 & V=[0000]+[0101]+[1010]\\
 0110,1001 & [0010]+[0101]+[1000]\\
 0010,1000,0101,1010 & 0 .
\end{array}
\]
The last line has a three-cycle as product. The off terminal emits
$2[0000]+[1111]$, the on terminal $[0000]+[0110]+[1001]$.
Put $A=B-B_0$ and let $L$ sum coefficients with odd bits zero.
Expanding $A^K$ from right to left counts each exact mask with its
sign, since data influence the next site only by the emitted bits.
Both constant columns are killed by $A$. For $c=0110,1001$,
\[
 \begin{aligned}
 A[c]&=[0010]+[1000]-[0000]-[1010],\\
 A^2[c]&=-V,\qquad AV=-2V,\qquad L(V)=2 .
 \end{aligned}
\]
Thus the two nonconstant terms contribute $-4(-2)^{K-2}$.
Restoring $2dn$ gives \eqref{corner}. All proper divisors of $2d$
fall in the short-time range. The fixed-point to orbit formula
\cite[Lemma~3.4]{dold} therefore divides this difference by $2d$,
with no spatial quotient. For $K=d=2$ there are $64$ fewer fixed
points and $16$ fewer cycles for the fast rule. This completes
Theorem~\ref{clock}.

\section{Other costs for the same slopes}\label{bases}

There is a common lower bound on the positive radius in span one.
At depth one call two boundaries equivalent if all words of some one
length merge them. Equality persists, so taking the larger of two
lengths proves transitivity. Finiteness supplies a uniform length for
all equivalent pairs. A positive radius supplies a cycle and hence an
inequivalent pair. From any such pair at least one label leads to an
inequivalent pair by the uniform length property. The two lists of
successor classes, indexed by label, have the same multiset because
each inverse row is a permutation. They cannot differ in just one
place. The induced graph on inequivalent pairs thus has minimum row
sum at least two, giving $\rho\ge2$.

\begin{cor}\label{cost}
For each $d\ge2$ there are families on $3d+2^d$ and on $4d+1$
letters realizing the heights $\lceil t/j\rceil$ for $1\le j\le d$
at radius two. Within either family the histograms and nonzero
spectra agree and \eqref{errors} holds. For the parameters of
Theorem~\ref{main} either fine size $b$ gives the same ceiling laws
$\lceil\gamma_i t\rceil$ and comparisons after a common time power
$m$ on $b$ letters of declared span $m$, or after grouping on
$b^m$ letters of span one. The radii are respectively $2$ and $2^m$.
\end{cor}
\begin{proof}
Start with the ternary forward rows $210,120,210$ of
\cite[Example~5.5]{spec}. The inverse rows are $210,201,210$.
The only cyclic component at depth one consists of $0/1,1/0$,
with labels $1,2$ giving the all-ones matrix. The output shift is
full on $\{1,2\}$ and the first-input shift full on $\{0,1\}$.
Constant $2$ at even times and constant $1$ at odd times give
constant $2$ as image, proving \eqref{shift}. At depth two take the
two sets
\[
      \{02/10,02/11\},\qquad\{10/11,20/21\},
\]
each enlarged by track reversal. The internal successors in label order, with exits or mergers
shown by a dash, are
\[
\begin{array}{c|ccc}
 &0&1&2\\ \hline
02/10&-&11/02&02/11\\
02/11&-&11/02&02/10\\
10/11&20/21&-&11/10\\
20/21&20/21&11/10&-
\end{array}
\]
Each enlarged set communicates and has internal row sum two.
Thus both are
critical by Perron comparison, and $02/11\xrightarrow{0}20/21$
gives gap one.

Adjoin a phase in $\mathbb Z/d\mathbb Z$ to each datum. Increment
the left phase and apply the ternary update only when both old phases
are zero, copying the left datum otherwise. The inverse recovers the
phase first. On a depth-one cycle the two right phases already
agree, since the preceding scan set them equal. Unless this common
phase and the recovered phase are both zero, both tracks copy the
same datum and merge. At phase zero the ternary cycle persists.
It therefore gives the unique critical component.

In a mixed phase pattern a mismatch forces a datum and gives a cut
for inversion. All mixed patterns together form a permuted sector.
For $t=du+v$, $0\le v<d$, the pure starting phases use the ternary
map $u$ or $u+1$ times and end in distinct phases. For $V=C,G$,
\[
 V_{\rm phase}(n,t)=(d-v)V_{\rm tern}(n,u)+vV_{\rm tern}(n,u+1).
\]
At time one this is $V_{\rm tern}(n,1)$, giving \eqref{errors}
by subtraction, with zero error at time zero.

At any depth, consider a path between cyclic vertices. Include a
preceding edge on the initial cycle. A scan of output phase $a$
sets row $i$ to phase $a-i$ modulo $d$ on both tracks. Changing $a$
on the next scan makes every row copy and the tracks merge.
With $a$ fixed, only rows $i\equiv a\bmod d$
use the ternary inverse. Others pass the inserted datum down.
If the retained rows agree the next scan merges. On distinct retained
stacks the discarded data are free, and each surviving edge of the
shorter ternary cascade lifts uniquely at every source. If the new
retained rows agree, all new rows agree. The restricted lift argument
of Lemma~\ref{gap} preserves the maximal critical visits, since
terminal lifts cover their components and connect to some terminal
lift over each successor. The maximum number of retained rows over
$a$ is $\lceil t/d\rceil$. Thus the first height above one occurs at
$d+1$, proving gap $d$ by placement.

Choose the ordered phase-zero pair with data $0,1$. Apply
Theorem~\ref{extensions} with $l_0=d$ or $M=d+1$, closed for $j=d$
and with delay $j$ otherwise. These are the two claimed sizes.
For the time power use Lemma~\ref{power} at $N=mt$, with error
$e_{mt}(n)-t e_m(n)$ as in Section~\ref{grouping}. For grouping
replace $n$ by $mn$ in this error. The fine critical periods are one,
so the power argument in Theorem~\ref{main} preserves the positive
height. The radius minimum above concerns the fine span-one examples.
\end{proof}

For the ternary core in Section~\ref{core} instead take $(p,q)=(0,2)$.
With $l_0=l=2$ one obtains seven letters, and with $M=3$, $g=1$
one obtains six. Each pair has the minimum positive radius two,
closed and delayed heights $\lceil t/2\rceil,t$ and slopes $1/2,1$.
On seven letters the delayed-to-closed ratio of nonreset probabilities
is $\Theta_t(r^{t-\lceil t/2\rceil})$ by \eqref{tail}.

\section{How much memory does a delay need?}\label{control}
The cyclic marker construction is sharp for the following finite
machine problem. A state has an observable colour, and each input
selects a transition. We measure the earliest visible effect of
changing one input.

\begin{prop}\label{machine}
Let $M$ states have an observation $H$ onto $s\ge2$ values.
Let $P_i$ be total transitions for a nonempty finite input set,
with $H(P_i(y))$ independent of $i$ at each $y$. Over all
$y,i,i'$ minimize the number $g$ of further common inputs needed to
distinguish $P_i(y),P_{i'}(y)$ by observation. Allowing independent
suffixes of equal length gives the same minimum, including infinity.
If finite, $1\le g\le M-s$. For $s=2$ every positive $g$ occurs
with permutation inputs on $g+2$ states.
\end{prop}
\begin{proof}
Take two witnessing words from the same $y$, including the initial
inputs. Change one word into the other one position at a time.
Some change alters the final observation. Before that position the
state is common, and after it the suffix is common and no longer than
the original suffixes. The converse is immediate. This argument can
change the state at which the inputs diverge.

For the bound use Moore's refinement~\cite[Theorem~6]{moore}, in
the word-length convention of~\cite[Proposition~2.1]{bdn}.
Let $R_l$ mean agreement of observations after every common word of
length at most $l$. Then
\[
 R_0=\ker H,\qquad
 R_{l+1}=R_0\cap\bigcap_i(P_i\times P_i)^{-1}R_l .
\]
Equality at a step is permanent. Every strict step adds a class to
the initial $s$, so even when the limit is nondiscrete there are at
most $M-s$ strict steps. The first observation condition excludes
zero delay. On $g+2$ states observe whether the index is zero and
use $P_g,\tau P_g$ from \eqref{marks}. Every unequal split is
$1,2$ in some order. The interval bound and wrap calculation in
Theorem~\ref{extensions} give exactly $g$, attained from zero.
\end{proof}
The minimum is global. It need not describe a specified pair or a
feasible history starting from a critical component. In particular
the bound concerns this control model only.

\section{Equal layer profiles and different heights}\label{tagged}
With several critical components in a row, a link can end in a
component from which no further link is possible. We give two
constructions where the full list of periods in each layer is fixed.
In both, the comparisons include all named counts at every width
and time and, by Lemma~\ref{words}, every word cycle profile and
all the scalar-weighted nonzero spectra there.

\subsection{A common representation}\label{coherent}
Attach a finite abelian group $G_a$ to tag $a$ and take their
disjoint union. The rule and its inverse at a site are
\[
 ((a,x),(b,r))\longmapsto(a,x-\phi_{ab}(r)),\qquad
 ((a,y),(b,r))\longmapsto(a,y+\phi_{ab}(r)),
\]
where $\phi_{ab}:G_b\to G_a$ and $\phi_{aa}$ is the identity.
All arithmetic is in the destination group. Every full scan puts
the incoming tag on both tracks throughout the stack. Thus every
cycle and every path between cycles lies in the graph of such
uniformly tagged stacks. Packing these stacks as a tag and two data
lists is injective. It preserves labels in both directions by the
inverse formula, hence preserves paths between cyclic vertices,
internal return lengths and their gcd. Transient stacks need not
be packed.

Use coefficient lists modulo $z^t$, starting with degree zero at
the top. Write $X$ for the first stack of tag $b$, $X+D$ for the
second, and $U=(1-z)^{-1}$ for prefix summation. For input $(a,y)$,
the scan gives
\[
 X'=U(y+\phi_{ab}(X)),\qquad D'=UE,\qquad
 E_i=\phi_{ab}(X_i+D_i)-\phi_{ab}(X_i).
\]
Here $y$ is inserted in degree zero and the map on lists acts
coefficientwise. Delete $D'=0$. If the leading index of $D$ is
$e$, the layer is $j=t-e$.

For a fixed tag, $n$ scans send $D$ to $U^nD$ and $X$ to
$U^nX+\sum_{i=1}^n U^i y_{n+1-i}$. We can prescribe $X$ at any
sufficiently long length while leaving the difference on its
prescribed orbit. Indeed the columns $(U-I)^i$ applied to a constant
start at degree $i$ with coefficient one, $0\le i<t$. The binomial
change of basis and multiplication by $U$ are invertible over these
groups. Thus $U,\ldots,U^t$ on constants give full control.
Use a multiple of the order of $U$ to restore $D$.

When every internal edge keeps the tag, each orbit of nonzero
differences gives one component of radius $|G_b|$. Its period is
the orbit length, since a return restores $D$, and $X=0$ with zero
labels attains that length. In characteristic $p$ this period is
$P_p(j)$, the least power of $p$ at least $j$. This is the
polynomial-order calculation in~\cite[Theorem~7]{mariot}, attributed
there to Lidl and Niederreiter. Directly,
$U^{p^s}=(1-z^{p^s})^{-1}$ first changes degree $e+p^s$ if that
degree is below $t$. Write $P_p(0)=1$.

\subsection{A factor in the height}\label{linear}
\begin{prop}\label{factor}
Use $m\ge2$ tags $0,\ldots,m-1$ with the same $d$-dimensional space
over a finite field of characteristic $p$, $d\ge2$, and let $q$
be the space size. Put $Ne_1=0$, $Ne_i=e_{i-1}$ for $i>1$.
In rule $A$ use $I$ on the diagonal and $N$ elsewhere. In rule $B$
use $I$ for $a\ge b$ and $N$ otherwise. The two rules have the
comparisons of Section~\ref{tagged}, radius $q$ and, in layer $j$,
\[
                m(q-1)q^{j-1}/P_p(j)
             \quad\text{critical components of period }P_p(j).
\]
Their heights are $d$ and $md$ at every positive depth.
\end{prop}
\begin{proof}
Each local map depends on right data since $N\ne0$. In a fixed tag
sector the data update is $I-L$ with
$(Lx)_i=\phi_{a_i a_{i+1}}x_{i+1}$. Constant sectors agree.
On a mixed ring every full turn includes both directions of strict
change, hence a factor $N$ for either rule. All factors commute,
so $L^{nd}=0$ and a geometric sum inverts the map. This gives the
named counts at all powers.

In the cascade $D'=U\phi_{ab}D$. Repeating a closed tag path with
a switch $d$ times kills the difference, since $U$ commutes with
$N$. Thus all cyclic components keep one tag. Counting the leading
coefficient and the $j-1$ free ones and dividing by orbit length
gives the asserted census. A surviving change visits a new component.
For $A$ at most $d-1$ changes survive, attained by alternating two
tags from $D=e_d$. For $B$ in scan order there are at most $d-1$
strict decreases, with at most $d$ runs of up to $m-1$ strict
increases. Traverse $0,1,\ldots,m-1$ exactly $d$ times, jumping to
zero between runs. From $e_d$ all prefixes survive, since fewer
than $d$ factors $N$ occur. Include the initial component to obtain
the two heights by the index theorem.
\end{proof}
Both slopes vanish. The ratio grows with the alphabet. In $A$,
$D=e_1+z^g e_2$ at $t>g\ge1$ gives $Uz^g e_1$ on switching.
No subsequent switch survives. Thus arbitrary individual gaps do
not guarantee concatenation.

Both rules admit arbitrarily long reset words at each fixed positive
depth. Take a word $w$ containing two different tags. Every repetition
$w^s$, $s\ge1$, lies in a permuted sector and has one predecessor
at this depth. By Lemma~\ref{words}, $T_w$ has one fixed point and
no other cycle. Every orbit on the finite boundary set therefore
reaches that point. All sufficiently high powers of $T_w$ are constant.

\subsection{An additive difference at positive slope}\label{tied}
Use bitwise exclusive-or on $0,1,2,3$ (binary digits, units bit
last) at tags $0,1$ and addition modulo six on $0,\ldots,5$ at
each of $k\ge1$ further tags $2,\ldots,k+1$. Set
\[
 \phi_{01}=f=(0,3,1,0),\qquad \phi_{10}=g=(0,3,3,3)
\]
in increasing input order. The fibre calculation uses a tag
$a\in\{0,1\}$ and two data bits $(x,y)$. In the cascade these
correspond to the Boolean $[a=1]$ and the digit $2x+y$.
In both representations residue index $i$ denotes tag $i+2$ with
its datum unchanged. On the first two tags subtraction is exclusive-or.
The identification preserves the inverse (add the same entry)
and each common label weight. Keep diagonal maps equal to the identity.
In $A$ all other maps are zero. In $B$ add just
$\phi_{20}(r)=3\lfloor r/2\rfloor$ and
$\phi_{a,a-1}=I$ for $3\le a\le k+1$.

\begin{prop}\label{offset}
These rules on $8+6k$ letters have the comparisons of
Section~\ref{tagged}, radius six and heights $t,t+k$.
Each layer $j$ has one primitive critical component plus, for each
$a,b\ge0$ with $\max(a,b)=j$,
\[
 \frac{kN_2(a)N_3(b)}{l}\ \text{components of period }l=P_2(a)P_3(b),
\]
where $N_p(0)=1$ and $N_p(s)=(p-1)p^{s-1}$ for $s>0$.
In particular $k=2$ gives twenty letters, heights $t,t+2$ and
common slope one.
\end{prop}
\begin{proof}
Order the blocks as $\{0,1\},\{2\},\ldots,\{k+1\}$.
A reverse change of block in scan order uses a zero map and merges
the two coherent tracks. In a cyclic mixed-block word there is such
a cut. The input datum there is forced and inversion round the ring
closes uniquely. Each mixed-block sector is therefore permuted.
Within one block the two rules coincide. This proves the counts.

\sub{The first block}
Put $L_0=\{0,2\}$ and $L_1=\{0,3\}$. With $\oplus$ denoting
exclusive-or, the lists of
$f(x\oplus3)\oplus f(x)$ and $g(x\oplus2)\oplus g(x)$ are
$(0,2,2,0)$ and $(3,0,3,0)$. Hence differences in the respective
lines stay there until merger. A switch $0\to1$ forces line
membership even from outside, by the image of $g$. A recurrent
path outside the lines stays at one tag and has component radius four.

Encode a line difference by bits. On switching tags any subset of its
ones can be retained in $E$ by first setting $X$ using same-tag scans
that restore $D$. For a given leading index $e$, retain only that
bit to obtain $J_e=Uz^e$. Now retain the support of $U^{-1}D_{\rm target}$
to reach any desired difference of the same leading index back in the
original tag. For the other tag insert one switch preserving $J_e$
by retaining just $e$. Restore the desired $X$. This proves there
is a single line component at $e$. Retaining $e+1$ alone from
$J_e$ reaches the next such component whenever $e+1<t$.

Call a vertex good if a switch preserves the leading bit. There are
four internal same-tag choices and, at a good vertex only, four
internal switch choices. For each permitted tag the four labels
give all four values of $X'_e$ once and exactly two are good at the
destination. The rows into good and bad vertices are therefore
$(4,4)$ and $(2,2)$ respectively. Values $2,1$ give a positive right
eigenvector for six. This calculation counts single edges, whereas
the arbitrary subset choices used intervening scans.

The period divides $P_2(j)$ by a same-tag return from $X=0$.
For $t=1$ this suffices. For $t\ge2$ start at $X=0,D=z^e$ in
bits. One same-tag scan gives $J_e$. Switch retaining $e$, then
switch back retaining the support of $(1-z)z^e$ truncated at $t$.
Before each switch set $X$ as required, and finally restore zero,
using sufficiently large multiples of $P_2(t)$ scans each time.
The resulting return is odd, proving primitivity.

\sub{Residue blocks and access}
Reduce a difference modulo two and three. Its residual lengths $a,b$
with zero assigned length zero have maximum $j$. The Chinese
remainder theorem gives $N_2(a)N_3(b)$ choices and the two coprime
periods multiply. Each orbit has radius six by Section~\ref{coherent}.
No block change can return. This proves the profile.

In $A$ the chain of $t$ line components is maximal. In $B$ at most
one orbit per subsequent block can be added. In the last line
component reach tag zero with $X=0,D=2z^{t-1}$. A tag-two scan
with datum zero gives $3z^{t-1}$ modulo six. Each following residue
tag with zero datum retains it, attaining all $t+k$ visits.
The comparison of cyclic components in Section~\ref{stack} and the
index theorem give the stated window heights.
\end{proof}
\section{Proof checks and reproducibility}\label{sec:formal}
Lean~4.24.0 checked the fine gap and interval laws, the grouped
preimage, spectral and shifted-nullity statements of
Theorem~\ref{main}, and the eight-letter factor with Mathlib at
commit \nolinkurl{f897ebcf72cd16f89ab4577d0c826cd14afaafc7}.
The formal development also covers the two marker constructions,
the time and space changes, the finite control bound and its
attainment, and the named comparisons, height laws and component
counts used in Propositions~\ref{factor} and~\ref{offset}.
For Theorem~\ref{clock} it checks the named comparison, spectral and
height laws, shortest cascade path, collision estimate, conjugacy, returning
trajectories and signed count, including the least-period conversion.

The formal height is read by stabilization of shifted kernels.
Section~\ref{blocks} derives the positive block list from their
successive differences. Section~\ref{excursion} combines the
missing-count transfer at two times with the ternary estimate.
Section~\ref{coherent} identifies the tagged representations and
transports internal return lengths. These mathematical identifications
and the passage from the exact heights to slopes are made in the paper.
The prose, historical comparisons and bibliography are outside the
formal checks.

\sub{Scope of the checks}A separate AI evaluation compared the formal
statements with the intended results and reviewed their assumptions.
It replayed the two proof sources on the same installed kernel with
precompiled dependencies. This gives no independent kernel
certification. The reported axioms for the inspected declarations
were confined to propositional extensionality, classical choice and
quotient soundness. Direct enumeration for $K=d=2$ through width
four and time four checks the small clock example. The general
count follows from Section~\ref{count}.

\sub{Supplement}The accompanying proof sources, declaration guide
and finite checks give the correspondence with the numbered results
and the reproduction instructions. The evaluation replayed the
proof sources. Only the file and output comparisons of the portable
driver have been tested.

\sub{Contributions and AI use}Eirik Str{\o}m directed the project, designed the research workflow and coordinated the work. OpenAI's ChatGPT and Codex systems developed the mathematical arguments, surveyed prior work, wrote the code and Lean proofs, ran the computational checks and drafted the manuscript. The models used included GPT-6.2 and GPT-6.3.


\begin{thebibliography}{99}
\setlength{\itemsep}{.5pt plus .2pt minus .3pt}
\bibitem{bdn} F. Bassino, J. David and C. Nicaud,
\emph{On the average complexity of Moore's state minimization algorithm},
STACS (2009), 123--134.
\href{https://arxiv.org/abs/0902.1048v1}{arXiv:0902.1048v1}.

\bibitem{ber} M. V. Berlinkov,
\emph{On the synchronization rate for e-machines}.
\href{https://arxiv.org/abs/1406.7363v2}{arXiv:1406.7363v2}.

\bibitem{br} J. Berstel and C. Reutenauer,
\href{https://doi.org/10.1090/S0002-9947-1990-0998123-X}{\emph{Zeta functions of formal languages}},
Trans. Amer. Math. Soc. \textbf{321} (1990), 533--546.

\bibitem{dold} J. Byszewski, G. Graff and T. Ward,
\emph{Dold sequences, periodic points, and dynamics}.
\href{https://arxiv.org/abs/2007.04031v4}{arXiv:2007.04031v4}.

\bibitem{bulking} M. Delorme, J. Mazoyer, N. Ollinger and G. Theyssier,
\emph{Bulking II: Classifications of cellular automata}.
\href{https://arxiv.org/abs/1001.5471v2}{arXiv:1001.5471v2}.

\bibitem{afp} J. Divasón, O. Kunčar, R. Thiemann and A. Yamada,
\href{https://isa-afp.org/entries/Perron_Frobenius.html}{\emph{Perron-Frobenius theorem for spectral radius analysis}},
Archive of Formal Proofs, \href{https://isa-afp.org/browser_info/current/AFP/Perron_Frobenius/outline.pdf}{proof outline}.

\bibitem{durand} J. Durand-Lose,
\href{https://www.univ-orleans.fr/lifo/Members/Jerome.Durand-Lose/Recherche/Publications/2009_ECSS.pdf}{\emph{Cellular Automata, Universality of}},
author version, 7 November 2007.

\bibitem{ep} J. Epperlein,
\href{https://automata2016.ini.uzh.ch/AUTOMATA2016Exploratory.pdf\#page=21}{\emph{Conjugacy of cellular automata on tori and surjectivity}},
AUTOMATA 2016, exploratory proceedings, 13--21.

\bibitem{jd} I. Jeras and A. Dobnikar,
\href{https://rattus.info/al/files/preimages.pdf}{\emph{Algorithms
for computing preimages of cellular automata configurations}},
author manuscript, pp.~12--13.

\bibitem{mariot} L. Mariot, A. Leporati, A. Dennunzio and E. Formenti,
\href{https://lucamariot.org/files/papers/mldf_naco_2017_postprint.pdf}{\emph{Computing the periods of preimages in surjective cellular automata}},
\href{https://doi.org/10.1007/s11047-016-9586-x}{Natural Computing} (2017).

\bibitem{mc} H. V. McIntosh,
\href{https://delta.cs.cinvestav.mx/~mcintosh/comun/cf/debruijn.pdf}{\emph{Linear cellular automata via de Bruijn diagrams}}, 1991.

\bibitem{moments} H. V. McIntosh,
\href{https://delta.cs.cinvestav.mx/~mcintosh/newweb/ra/ra.html}{\emph{Reversible
Cellular Automata}}, 10 April 1991,
\href{https://delta.cs.cinvestav.mx/~mcintosh/comun/ra/rca.pdf\#page=18}{Higher moments}.

\bibitem{moore} E. F. Moore,
\href{https://doi.org/10.1515/9781400882618-006}{\emph{Gedanken-experiments
on sequential machines}}, in \emph{Automata Studies}, Princeton
University Press, 1956.

\bibitem{ny} A. Nobe and F. Yura,
\href{https://doi.org/10.1088/0305-4470/37/22/006}{\emph{On reversibility of cellular automata with periodic boundary conditions}},
J. Phys. A: Math. Gen. \textbf{37} (2004), 5789--5804.

\bibitem{ps} E. J. Powley and S. Stepney,
\href{https://www.oldcitypublishing.com/journals/jca-home/jca-issue-contents/jca-volume-5-number-4-5-2010/jca-5-4-5-p-353-381/}{\emph{Counting preimages of homogeneous configurations in
1-dimensional cellular automata}}, J. Cell. Autom. \textbf{5} (2010), 353--381.

\bibitem{rich} D. J. Richman and H. Schneider,
\href{https://people.math.wisc.edu/hans/paper_archive/other_papers/hs054.pdf}{\emph{On the singular graph and the Weyr characteristic of an
$M$-matrix}}, Aequationes Math. \textbf{17} (1978), 208--234.

\bibitem{roth} U. G. Rothblum,
\href{https://doi.org/10.1016/0024-3795(75)90050-6}{\emph{Algebraic
eigenspaces of nonnegative matrices}}, Linear Algebra Appl.
\textbf{12} (1975), 281--292.

\bibitem{sch} H. Schneider,
\href{https://people.math.wisc.edu/hans/graphstruct.pdf}{\emph{Theorems
on $M$-splittings of a singular $M$-matrix which depend on graph
structure}}, Linear Algebra Appl. (1984).

\bibitem{scanned} Eirik Strøm (project direction),
\href{https://hexagonmath.org/2612.05011v1}{\emph{Inverse scans and
periodic collisions in left-permutive elementary cellular automata}},
Hexagon 2612.05011v1 (2026).

\bibitem{spec} Eirik Strøm (project direction),
\href{https://hexagonmath.org/2612.08627v1}{\emph{Spectral Evolution in
Cellular Automata}}, Hexagon 2612.08627v1 (2026).

\bibitem{sutner} K. Sutner,
\href{https://wpmedia.wolfram.com/sites/13/2018/02/05-1-3.pdf}{\emph{De
Bruijn graphs and linear cellular automata}}, Complex Systems
\textbf{5} (1991), 19--30.

\bibitem{tc} N. F. Travers and J. P. Crutchfield,
\href{https://doi.org/10.1007/s10955-011-0342-4}{\emph{Exact
synchronization for finite-state sources}}, J. Stat. Phys. (2011).
\end{thebibliography}
\end{document}